\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{fancyhdr}
\usepackage{booktabs,tabularx}
\usepackage[hyphens]{url}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Integral Expansion and Waist Inequalities on Covers of Higher-Rank Locally Symmetric Spaces},pdfauthor={Xuyang Peng}}
\providecommand{\mathscr}{\mathcal}
\allowdisplaybreaks[1]
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\N}{\mathbb N}
\newcommand{\Hh}{\mathbb H}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Hom}{Hom}

\title{\Large\bfseries Integral Expansion and Waist Inequalities\\on Covers of Higher-Rank Locally Symmetric Spaces}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $M$ be a closed locally symmetric manifold of noncompact type
whose fundamental group is an irreducible lattice in a connected
semisimple real Lie group of real rank at least two with finite center
and no compact factors. On every connected finite Riemannian cover
of $M$, every continuous map to the plane has a fiber whose
codimension-two Hausdorff content at a fixed scale is at least a
constant times the volume of the cover. In rank at least three we
obtain a codimension-three Hausdorff measure bound for Lipschitz
maps to $\mathbb R^3$ and a linear lower bound for the integral
codimension-two systole when the base is oriented.
The proofs use a uniform bound for the support of integral
primitives and a local bound for their mass in the next degree.
We also prove topological overlap for connected finite covers of
finite connected two-complexes with Kazhdan fundamental group.
For the real Lie lattices above we obtain finite orbits on
real-acyclic simplicial complexes below the rank. In rank at least
three the integral homology in codimension two vanishes on every
connected infinite cover of $M$.
\end{abstract}

\tableofcontents

\section{Introduction}

Consider a closed quotient $M$ of three hyperbolic planes by a
torsion-free lattice in $\mathrm{PSL}_2(\R)^3$ projecting densely
to every pair of factors. How small can all the fibers of a map
be as we pass to larger covers of $M$? Write $Y$ for a connected
finite Riemannian cover. We prove the following estimates with
constants depending only on $M$.
\begin{itemize}
\item For every continuous $f:Y\to\R^2$ some fiber has
four-dimensional Hausdorff content at scale $r_0$ at least
$c\vol(Y)$.
\item For every Lipschitz $f:Y\to\R^3$ some fiber has
three-dimensional Hausdorff measure at least $c\vol(Y)$.
\item The infimum of the masses of integral Lipschitz four-cycles
representing nonzero classes is comparable to $\vol(Y)$. On every connected
infinite cover the fourth integral homology vanishes.
\end{itemize}
The scale $r_0>0$ bounds the radii of the balls in the definition
of content. Without a scale restriction a single large ball
can make a covering estimate insensitive to the volume. The
last assertion includes torsion. The upper bound on the systole
uses the invariant area forms of the factors, which descend to
nonzero classes since their product is a volume form.

\subsection{Waists and topological overlap}

The example illustrates Theorems~\ref{geo:T}, \ref{geo:V},
\ref{geo:systoles} and~\ref{geo:X} and Corollary~\ref{geo:freedom}.
For clarity we give the manifold conclusions in a common setting.
Let $M$ be a closed locally symmetric $m$-manifold of noncompact
type with fundamental group an irreducible lattice in a connected
semisimple real Lie group with finite center and no compact factors.
Let $r$ be the real rank. The projection convention is specified
in Section~\ref{sec:spectral}. On all connected finite Riemannian
covers $Y\to M$ we have
\[
\begin{aligned}
 r\ge2,\quad f:Y\to\R^2\ \text{continuous}\quad
   &\Longrightarrow\quad
       \exists y\quad\mathcal C^{m-2}_{r_0}(f^{-1}(y))\ge c\vol(Y),\\
 r\ge3,\quad f:Y\to\R^3\ \text{Lipschitz}\quad
   &\Longrightarrow\quad
       \exists y\quad\mathcal H^{m-3}(f^{-1}(y))\ge c\vol(Y).
\end{aligned}
\]
The constants depend on the base. In the second assertion $c$
is independent of the Lipschitz constant. Both theorems allow a
fixed closed oriented manifold of the corresponding dimension as
target. Theorem~\ref{geo:V} includes a regular-value conclusion
for smooth maps under a further condition on fiber dimension.
Theorem~\ref{geo:systoles} gives a linear filling estimate in
codimension two on an oriented base of rank at least three, for
small integral cycles on finite covers and all finite integral
cycles on infinite covers.

Bader and Sauer~\cite{geomBSW} prove a codimension-two waist for
real analytic maps in the presence of property~(T). Sauer
\cite{geomSauer} states the smooth version. We allow continuous
maps, and the lattice hypothesis includes products of rank-one
groups without property~(T). The results of Fr{\k a}czyk and
Lowe~\cite{geomFLold,geomFL} address ranges of dimensions for
particular symmetric spaces. We keep the base fixed and use
low-degree cohomology of its fundamental group to handle all
its connected finite covers.

For a finite connected two-dimensional simplicial complex $X$
with Kazhdan fundamental group, Theorem~\ref{geo:S} gives the
finite-complex, connected-cover case of
\cite[Conjecture~103]{Survey}. For any continuous map of the cover
to the plane, a single point belongs to the images of a uniform
positive fraction of its triangles. The same conclusion holds
for the lattice classes in Section~\ref{sec:spectral}.

\subsection{Two kinds of integral filling}

Suppose a cochain records signed intersections. Its support counts
the simplices that contribute, while its $\ell^1$ norm also sees
the multiplicities. For a continuous map, even a single triangle
can have arbitrarily large local degree. To count distinct triangles
we prove a support estimate, uniform over connected finite covers
$Y$ of a fixed finite connected simplicial complex $X$ whose fundamental group
has property~(T) or satisfies~\ref{geo:real} or~\ref{geo:local}.
For such $X$ we obtain
\[
 \min_{u\in C^0(Y;\Z)}|\supp(b-du)|\le C_X|\supp(db)|,
              \qquad b\in C^1(Y;\Z).
\]
Theorem~\ref{geo:R} allows all torsion-free abelian coefficients.
The proof first bounds small errors in circle-valued equations on
the sheets. We then vary the character of the discrete labels and
recover a discrete primitive from an approximate multiplicativity
identity. In Section~\ref{geo:overlap} a moving family of simplices
lets us apply the support estimate to fibers of continuous maps.

For the next degree we use the hypotheses of Theorem~\ref{geo:U}.
On an $N$-sheeted cover the integral estimate has the form
\[
 \|b\|_1\le\eps N\quad\Longrightarrow\quad
 \min_{a\in C^1(Y;\Z)}\|b-da\|_1\le C_X\|db\|_1,
             \qquad b\in C^2(Y;\Z).
\]
The smallness condition fits the proof of the Lipschitz waist. At
each step of a spanning tree in the target we can change the
primitive by a coboundary and start the next step with a small
primitive. Absolute intersection counts supply the mass bounds.
The same cochain estimate on dual cells detects nonzero integral
homology classes even when their images in real homology vanish.

\subsection{The role of infinite orbits}

The spectral input is uniform over transitive permutation actions.
For infinite orbits the exceptional simple factor can vary with
the orbit. We group the orbits according to this factor before
applying the comparison and vanishing theorems of
Bader, Bader, Bader and Sauer~\cite{BBBS}. This gives ordinary
cohomology vanishing below the rank for bundles of $L^p$ spaces
over infinite orbits, including $p=1$. For instance,
Theorem~\ref{geo:W} gives a finite vertex orbit for any simplicial
action of a lattice as in~\ref{geo:real} on a nonempty real-acyclic
complex of dimension less than $r$. It extends the conclusion of
\cite[Corollary~6.11]{BBBS} to products without property~(T).
In degree two, exponentiating a summable primitive and solving a
second equation for its phase produces an integral primitive with
finite support. This is the step that passes from summable to
compactly supported fillings.
\section{Spectral estimates for finite and infinite orbits}\label{sec:spectral}

A finite transitive set and an infinite transitive set give two
different estimates after induction. The former has a gap on every
factor once constants are removed. For the latter we can lose one
rank-one factor, and its identity may depend on the orbit. We give
the proofs in the precise form needed here. These are the permutation
cases of the finite-dimensional transfer and four-return estimates
in \cite[Theorems~6.2 and~12.2]{Lattice}, where general estimates for individual walks are
proved.

\subsection{Lattices and induction}

We use two lattice hypotheses throughout.
\begin{enumerate}[label={\upshape(L\arabic*)}]
\item\label{geo:real} $\Gamma$ is an irreducible lattice in a connected
semisimple real Lie group $G$ with finite center and no compact factors.
\item\label{geo:local} $\Gamma$ is an irreducible cocompact lattice in
$G=\prod_{i=1}^l\mathbf G_i(k_i)$, where each $k_i$ is a local field
of characteristic zero and $\mathbf G_i$ is a simply connected almost
simple $k_i$-group with $\mathbf G_i(k_i)$ noncompact.
\end{enumerate}
In both cases $r$ denotes the sum of the local ranks, assumed at least
two. In both lattice hypotheses, irreducibility means that for every
simple factor $G_i$ the projection of $\Gamma$ into $G/G_i$ is dense.
In a direct product this requires density in each proper subproduct. In
case~\ref{geo:real} we can work with the product of the connected almost
simple factors and the preimage lattice. Indeed the complementary
projections are dense modulo a finite central subgroup, hence dense
by connectedness. The orbits of a pulled-back action are unchanged.
Inflation across the finite kernel preserves cohomology with real or
complex coefficients by averaging. In particular, all induction arguments
below can be carried out on this product.

For a linear isometric representation $V$ of $\Gamma$ let $I^pV$
denote $L^p$-induction with invariant probability on $X=G/\Gamma$.
In a measurable trivialization this is $L^p(X;V)$ with the action
by translation on the base and by the lattice cocycle on the fibers.
A gap means absence of almost invariant unit vectors. A family has
a common gap if its Hilbert direct sum has a gap. A measure $\mu$
acts by the average $W(\mu)=\int W(g)\,d\mu(g)$ in a representation
$W$. On a Hilbert space our inner products are linear in the first
entry.

\begin{proposition}\label{prop:orbits}
The following estimates are uniform over the indicated transitive
$\Gamma$-sets.
\begin{enumerate}
\item Under~\ref{geo:real} or~\ref{geo:local}, the family
$I^2 L^2_0(\Omega)$ for finite transitive $\Omega$ has a common
gap on each $G_i$. Use uniform probability on $\Omega$.
\item Under~\ref{geo:real}, each
$W_H=I^2\ell^2(\Gamma/H)=L^2(G/H)$ for $[\Gamma:H]=\infty$
has no $G_i$-invariant vectors for any $i$. The subgroups $H$
can be partitioned into finitely many classes. In each class
the family $W_H$ has a common gap on every factor with at most
one exception, of rank one and fixed throughout the class.
\end{enumerate}
\end{proposition}

For one factor the assertions follow from property~(T) and the
absence of invariant vectors by induction. Suppose there are several
factors. Write $K_0$ for the scalar representation on $L^2_0(X)$.
Each $G_i$ has a gap on $K_0$ by
\cite[Theorem~4.14 and Corollary~4.15]{BS}.

We use symmetric probabilities $\mu_i$ on $G_i$ with positive Haar
density bounded below on compact sets. We also require a constant
$C_K$ for every compact $K\subset G_i$ such that
\begin{equation}\label{eq:translate}
 \delta_u*\mu_i^{*n}*\delta_v \le C_K\mu_i^{*n}
       \qquad (u,v\in K,\ n\ge1).
\end{equation}
Take density proportional to $e^{-s\ell}$ for compact word length
$\ell$ and large $s$. Indeed the factors are compactly generated,
and powers of a compact generating neighborhood have at most
exponential volume growth by a finite covering of its square by
translates. Subadditivity gives \eqref{eq:translate} for one step,
and translating just the first and last steps proves the general
case. The average has norm less than one in any unitary representation
with a gap. Otherwise its square gives unit vectors with vanishing
integrated squared displacement against $\mu_i^{*2}$, hence against
Haar measure on compact sets. To get uniform convergence on compact
sets, bound the displacement at $g$ by the sum of the displacements
at $gu$ and $u$, and average $u$ over a compact identity neighborhood.
In particular
\[
 s_i=\|K_0(\mu_i)\|<1,\qquad
 q_i=\|\lambda_{G_i}(\mu_i)\|<1,
\]
using nonamenability for the regular representation $\lambda_{G_i}$.

\subsection{Finite orbits}

Fix $i$. Decompose $L^2_0(\Omega)$ into nontrivial irreducible
summands and let $\pi$ on $E$ be one of them, of dimension $d$.
Put $V=I^2\pi$ and $W=I^2(\pi\otimes\bar\pi)$. Choose a simple
factor $A$ different from $G_i$. The $A$-invariants in an induction
from a finite-dimensional representation are precisely the constant
sections valued in its invariant vectors. Indeed by
\cite[Proposition~5.1]{BBHP} they correspond to the part which
extends through the dense projection into $G/A$. Each factor of
that quotient has only trivial continuous finite-dimensional
unitary representations, by Howe--Moore. Thus $V^A=0$ and
$W^A=\C I_E$, identifying the fiber with Hilbert--Schmidt operators.

For a bounded unit section $f\in V$ and $a\in A$, put
\[
       F_a(f)(x)=\sqrt d\,\langle (V(a)f)(x),f(x)\rangle .
\]
By Howe--Moore~\cite{Ciob} its mean tends to zero as $a\to\infty$.
For any bounded section $h$,
\[
 \langle F_a(h), F_a(f)\rangle
   =d\langle W(a)[h\otimes\bar f],[h\otimes\bar f]\rangle
       \longrightarrow |\langle h,f\rangle|^2.
\]
The brackets denote the pointwise tensor. The weak limit of $W(a)$
is the projection onto the constant unit section $I_E/\sqrt d$.
In particular $\|F_a(f)\|_2\to1$. For $b\in G_i$ translation of
$F_a(f)$ by $b$ equals $F_a(V(b)f)$ since the two factors commute
and the common fiber unitary cancels. The translated coefficients
are bounded by $\|F_a(f)\|_2^2$. Integrating, separating the mean
and using Cauchy--Schwarz gives
\[
 |\langle V(\mu_i)f,f\rangle|^2
 \le\int|\langle V(b)f,f\rangle|^2\,d\mu_i(b)
 \le s_i .
\]
By density and self-adjointness, $\|V(\mu_i)\|\le\sqrt{s_i}$.
The constant is independent of $\Omega,\pi$ and $d$.

\subsection{Infinite orbits}

Assume~\ref{geo:real}. An invariant vector for $G_i$ in $W_H$
would correspond, by \cite[Proposition~5.1]{BBHP} or
\cite[Proposition~6.8]{BBBS}, to a vector $v\in\ell^2(\Gamma/H)$
whose orbit map is continuous through $\Gamma\to G/G_i$. This
map extends to the connected quotient by density and the isometry
property. Each coordinate takes values in the closed countable
set $\{0\}\cup v(\Gamma/H)$, so is constant. Then $v$ is invariant
and hence zero. By Howe--Moore each $G_i$ acts mixingly on $W_H$.

Fix distinct $i,j$ and write $P=W_H(\mu_i)$, $T=W_H(\mu_j)$.
We will show that
\begin{equation}\label{geo:either}
               \|P\|\le q_i\quad\text{or}\quad\|T\|^2\le s_j .
\end{equation}
On $Y=G/H$ use counting measure above $X$ with projection
$\rho:Y\to X$. For any nonempty relatively compact open $U\subset Y$
and $f=\mathbf1_U$,
\[
           \lim_n\|P^n f\|_2^{1/n}=\|P\|.
\]
Indeed \eqref{eq:translate}, applied to the conjugated $2n$-step
walk, gives $\|P^n W_H(g) f\|_2\le C_g\|P^n f\|_2$
for each $g\in G$ by nonnegativity. Covering a compact set by
finitely many translates of $U$ yields the same comparison for
every bounded compactly supported function in place of $W_H(g)f$.
The spectral theorem and density give the limit. The argument
applies also to $T$.

Assume $\|P\|>q_i$. Take $U$ about $eH$ with $\rho$ injective
there, and a smaller open neighborhood $U_0$ with the following
property. For $y,z\in U_0$ some $g$ in a fixed compact set sends
$z$ to $y$ and $U_0$ into $U$. Take $U_0$ to be the image of a
relatively compact identity neighborhood $O$ with $OO^{-1}O$
mapping into $U$. Write $h=\mathbf1_{U_0}$, $p_a=\langle W_H(a)f,f\rangle$.
Let $a,b$ be independent of laws $\mu_i^{*2n},\mu_j^{*2m}$.
Then $R_n=\mathbb E_a p_a=\|P^n f\|_2^2$ satisfies
$\mathbb E_a p_a^2=o(R_n)$. In fact $p_a\to0$ at infinity by
mixing, and the probability of each compact set $K\subset G_i$
is $O_K(q_i^{2n})$ by testing the regular average on
$\mathbf1_L,\mathbf1_{KL}$ for a compact identity neighborhood $L$.

Consider the expected integral over $Y$ of
\[
       f(y)f(a^{-1}y)f(b^{-1}y)f(a^{-1}b^{-1}y).
\]
For fixed $a$, summing $f(y)f(a^{-1}y)$ over each fiber gives an
indicator on $X$ of integral $p_a$. Pairing it with its $b$-translate
only increases the integral, by inclusion of the diagonal pairs.
Splitting off constants on $X$ gives an upper bound
$\mathbb E_a[p_a^2+s_j^{2m}p_a]=(s_j^{2m}+o_n(1))R_n$.
On the other hand, the same expected integral equals
\[
 \mathbb E_b\|P^n(f\,W_H(b)f)\|_2^2
            \ge \|P^n(f\,T^{2m}f)\|_2^2 .
\]
Put $t_m=\langle T^{2m}h,h\rangle$. For $y,z\in U_0$ take $g$
as above. Whenever $b^{-1}z\in U_0$ we have
$(gbg^{-1})^{-1}y\in U$. Thus \eqref{eq:translate} implies
$T^{2m}f(y)\ge c\,T^{2m}h(z)$ with $c>0$ independent of $m,y,z$.
Averaging in $z$ gives $f\,T^{2m}f\ge c t_m h/|U_0|$.
Positivity preservation and the comparison with $U_0$ as reference
give a lower bound $c' t_m^2 R_n$ for a fixed $c'>0$.
First let $n\to\infty$ for each fixed $m$, obtaining
$c't_m^2\le s_j^{2m}$. Taking $2m$-th roots and letting $m\to\infty$
proves \eqref{geo:either}.

Consequently at most one $i$ can satisfy
$\|W_H(\mu_i)\|>\max(q_i,\sqrt{s_i})$. All factors of rank at
least two have a common gap over the whole family by property~(T)
and absence of invariants. Partition according to the exceptional
rank-one index, including a class with none. This proves
Proposition~\ref{prop:orbits}.\unskip\nobreak\hfill\hbox{$\square$}\par
\section{Infinite orbits and compact support}\label{geo:infinite}

In this section the lattice is as in~\ref{geo:real}, except that
Lemma~\ref{geo:banach} also allows~\ref{geo:local}. We first pass
from the partition of infinite orbits in
Proposition~\ref{prop:orbits} to an ordinary cohomology vanishing
theorem. Taking $p=1$ then lets us construct primitives with finite
support and integral coefficients.

\begin{theorem}[Actions below the real rank]\label{geo:W}
Under hypothesis~\ref{geo:real}, every simplicial action of $\Gamma$ on a
nonempty real-acyclic simplicial complex of dimension less than $r$ has a
finite vertex orbit. In particular, every cellular isometric action on a
complete $\mathrm{CAT}(0)$ polyhedral complex of dimension less than $r$
has a fixed point.
\end{theorem}

Here real-acyclicity means vanishing of reduced homology over $\R$.
We use the usual polyhedral complexes with open vertex stars in the
barycentric subdivision, as in the cellular fixed point property
$\mathrm{FA}_n$. Cellularity matters. Projection of an irreducible
lattice in $\mathrm{PSL}_2(\R)^3$ onto one factor gives an isometric
action on the hyperbolic plane without a fixed point.

Bader--Bader--Bader--Sauer proved the two assertions for $G$ with
property~(T) \cite[Corollaries~6.11 and~1.17]{BBBS}. Fr{\k a}czyk and Lowe~\cite[Theorem~1.11]{geomFLold}
state a finite-orbit theorem for contractible complexes in the
dimension range $d\le r(X)$ of their topological waist theorem.
Their later paper \cite[p.~4]{geomFL} partially supersedes that
work and describes further work on actions and homology.
See also the discussion in \cite[after Corollary~1.17]{BBBS} of earlier fixed point results for cocompact product
lattices, and \cite{geomZhao} for actions on cube complexes with
solvable hyperplane stabilizers. We use the acyclicity criterion and
the ambient Banach cohomology theorem of \cite{BBBS}. The additional step handles
products without property~(T), including nonuniform lattices.

\subsection{Vanishing with one exceptional factor}

We use the induction notation of Section~\ref{sec:spectral}.
All cohomology in what follows is ordinary cohomology, with
continuous cochains for locally compact groups.

\begin{lemma}\label{geo:banach}
Assume~\ref{geo:real} or~\ref{geo:local}, and let $V$ be a separable
$L^p$-space, $1\le p<\infty$, with a linear isometric $\Gamma$-action.
Suppose $W=I^p V$ has a gap on every factor, with the possible exception
of one rank-one factor $A$ on which $W^A=0$. Then
\[
                       H^j(\Gamma,V)=0\qquad(0\le j<r).
\]
\end{lemma}

\begin{proof}
The comparison $H_c^j(G,W)\to H^j(\Gamma,V)$ is onto in this range
by \cite[Corollary~3.17]{BBBS} in case~\ref{geo:real} and is a topological
isomorphism by cocompact Shapiro \cite[Theorem~3.6]{BBBS} in
case~\ref{geo:local}. The induced space is again $L^p$ by its realization
as $L^p(G/\Gamma,V)$. For the ambient calculation in the real case we may
pass to $W^{Z(G)}$ over $G/Z(G)$ and then pull back to the product of the
real points of the algebraically simply connected covering groups. Indeed,
averaging over the finite center gives a contractive projection with
$L^p$ range, both finite kernels preserve cohomology, and the factor
conditions pass to the new module
\cite[Lemma~2.7 and proof of Corollary~5.13]{BBBS}.
Retain $G,W$ for the resulting group and module.

With gaps on all factors, \cite[Theorem~5.2]{BBBS} gives the desired
ambient vanishing. In the exceptional case write $G=B\times A$ and
$n=\rank B=r-1$. We adapt the treatment of the center of a Levi
subgroup in \cite[\S5.3.2]{BBBS}. Choose a torsion-free cocompact
lattice $\Lambda$ in $B$ (one may take a product of uniform lattices
and pass to finite index). It has a finite classifying space from the
symmetric spaces and buildings. Cocompact Shapiro, with the diagonal
action on the right, gives topological isomorphisms
\[
 H^k(\Lambda,W)\simeq H_c^k(B,L^p(B/\Lambda,W)).
\]
Each factor of $B$ still has a gap on the right by
\cite[Lemma~2.12]{BBBS}, applied to its probability preserving action on
$B/\Lambda$. Thus \cite[Theorem~5.2]{BBBS} gives vanishing for $k<n$
and Hausdorff cohomology at $k=n$.

The space $W$ is $L$-embedded, by reflexivity for $p>1$ and the $L^1$
bidual decomposition for $p=1$. Since $W^A=0$ and $\Lambda$ is of type
$\mathrm{FP}_n(\R)$, \cite[Corollary~2.24]{BBBS} now gives
\[
                H_c^k(\Lambda\times A,W)=0\qquad (k\le n).
\]
The point of Hausdorffness here is that an $A$-invariant class in degree
$n$ has a closed invariant affine space of representatives. In the
finite cochain model its translation space is $L$-embedded, so the
bounded orbit fixed point theorem gives an $A$-fixed representative,
necessarily zero. Finally restriction from $B\times A$ to
$\Lambda\times A$ is split injective by \cite[Corollary~3.7]{BBBS}.
\end{proof}

\begin{theorem}[Bundles over infinite orbits]\label{geo:coeff}
Assume~\ref{geo:real}. Let $D$ be a $\Gamma$-set with all orbits infinite
and let $1\le p<\infty$. Suppose $\Gamma$ acts linearly and isometrically on
\[
                         V=\bigoplus_{x\in D}^{\ell^p} E_x
\]
by carrying the $L^p$-space $E_x$ onto $E_{gx}$ by a linear isometry for
each $g\in\Gamma$. Then $H^j(\Gamma,V)=0$ for $0\le j<r$.
\end{theorem}

\begin{proof}
Partition the orbits in $D$ by Proposition~\ref{prop:orbits}(2).
This is a finite partition, so we may treat each part separately.
Within one part $I^2\ell^2(D)$ is a sum of the spaces $W_H$
for the corresponding orbits. It has no invariants on any factor
and a gap on all factors with at most one rank-one exception.

For an individual cocycle we may keep just the countably many orbits
meeting the supports of its values. In their fibers take separable closed
sublattices containing all the coordinate values and stable as a family
under the transports. These are obtained by iterating transports and
lattice operations on countable dense generating sets, then taking
closures. They are $L^p$-spaces by the abstract realization theorem
\cite[Theorem~2.3]{BBBS}. As usual, real coefficients can be treated
by complexification and taking real parts. For real $L^p$ isometries
the complexification is isometric, as is seen by averaging the $p$-th
power of the real part over rotations.

On each part, taking the $p/2$ powers of the fiber norms defines an
equivariant map
\[
               I^pV\longrightarrow I^2\ell^2(D).
\]
It sends unit vectors to unit vectors and is uniformly continuous there.
Indeed the norm map is contractive into scalar $L^p$, and on nonnegative
functions the power map into $L^2$ is H\"older for $p\le2$ and Lipschitz
on the unit ball for $p>2$ by H\"older's inequality. The asserted
gaps and absence of fixed vectors therefore pass to $I^pV$.
Lemma~\ref{geo:banach} proves the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geo:W}]
If every vertex orbit is infinite, so is every simplex orbit, since the
vertices of finitely many simplices form a finite set. The completed
simplicial chains in each degree are signed permutation $\ell^1$-modules.
Theorem~\ref{geo:coeff} gives vanishing in degree $k$ with coefficients
in the completed $k$-chains for every $0\le k\le\dim X$, where $X$
is the complex. This contradicts \cite[Theorem~6.3]{BBBS}.
For the polyhedral assertion pass to the barycentric subdivision.
Contractibility gives real-acyclicity here. Indeed, restrict the geodesic
contraction to a finite subcomplex times the interval. The inverse
images of the open stars give a cover of this compact polyhedron.
After sufficiently fine subdivision the star criterion gives a
simplicial approximation, whose end maps approximate the inclusion and
a constant. Thus the inclusion induces zero on reduced homology and
every finite cycle bounds. The circumcenter of a finite orbit in a
complete $\mathrm{CAT}(0)$ space is fixed.
\end{proof}

\subsection{Integral induction and homological dimension}

For $H<\Gamma$ and a left $\Z H$-module $E$ let
$\mathcal I_HE=\Z\Gamma\otimes_{\Z H}E$, the finitely supported sections
of the associated bundle over $\Gamma/H$.

\begin{theorem}\label{geo:X}
Assume~\ref{geo:real} and $[\Gamma:H]=\infty$. Then
\[
 \begin{aligned}
 H^j(\Gamma,\mathcal I_H E)&=0 &&(j=0,1,\ \text{all }E),\\
 H^2(\Gamma,\mathcal I_H E)&=0 &&(r\ge3,\ E\subseteq\Z[S]
                                      \text{ for an }H\text{-set }S).
 \end{aligned}
\]
In particular the second line applies to $E=\Z$. If $\Gamma$ is
torsion-free and uniform and $m=\dim(G/K)$ for a maximal compact $K$,
then
\[
 \operatorname{hd}_{\Z}(H)\le m-2,\qquad
 H_{m-2}(H,E)=0\quad(r\ge3,\ E\subseteq\Z[S]).
\]
\end{theorem}

The dimension bound gives the rank-two inequality of
Connell--McReynolds--Wang \cite[Conjecture~2]{geomCMW} for groups with
finite center, without finite generation of $H$. In the simple rank-two
case with finite center it already follows
from property~(T) via property~FW. The argument also covers irreducible
lattices in products without property~(T). In rank three the remaining
degree for the dimension bound $m-3$ is $m-2$ with arbitrary coefficients.

\begin{proof}
Invariant finitely supported sections vanish by transitivity. Given a
one-cocycle $b$ with coefficients in $\mathcal I_HE$, modify the action
on the underlying set of the bundle by
\[
                    g*e_x=g e_x+b(g)_{gx}.
\]
The cocycle law gives an action. Write $F$ for the underlying set of this bundle and $Z$ for the
zero section. Every orbit in $F$ projects onto $\Gamma/H$, so is
infinite. Since $b(g)$ has finite support, $gZ$ differs from $Z$
by a finite set. Thus $g\mapsto g\mathbf1_Z-\mathbf1_Z$ is a
cocycle in $\ell^2(F;\R)$. By Theorem~\ref{geo:coeff} it has the
form $gv-v$ for some $v\in\ell^2(F;\R)$. The invariant set
$\{\mathbf1_Z-v>1/2\}$ differs from $Z$ by a finite set.
It has one
point in each fiber, since this holds off finitely many fibers and the
base is transitive and infinite. The resulting section $w$ has finite
support and $b(g)=w-gw$.

In degree two first take $E=\Z[S]$, so that $\mathcal I_HE=\Z[D]$
for the induced set $D=\Gamma\times_H S$. Its orbits are infinite by
projection onto $\Gamma/H$. For $z\in Z^2(\Gamma,\Z[D])$,
Theorem~\ref{geo:coeff} gives $u\colon\Gamma\to\ell^1(D;\R)$ with $du=z$.
Exponentiate coordinatewise and set
\[
                a_g=\exp(2\pi i u(g)),\qquad U_gf=a_g\,g f.
\]
Integrality gives $a_{gh}=a_g\,g a_h$, so $U$ is a monomial representation
on $\ell^1(D;\C)$. Its action extends to all functions, and
$U_g\mathbf 1-\mathbf 1=a_g-1$ is a summable cocycle. Applying
Theorem~\ref{geo:coeff} in degree one to $U$ gives $w\in\ell^1(D;\C)$
such that $\mathbf 1-w$ is $U$-invariant. Its modulus is constant on
each infinite orbit, necessarily one. The principal argument divided by
$2\pi$ gives $v\in\ell^1(D;\R)$ by comparison with chord length. Now
\[
                u(g)+g v-v\in\ell^1(D;\Z)=\Z[D]
\]
and its differential is $z$. For a submodule $E\subseteq\Z[S]$ use
exactness of induction and the vanishing in degree one for the quotient.
The resulting map in degree two is injective.

Finally the torsion-free uniform lattice is an orientable Poincar\'e
duality group of dimension $m$, since $G$ is connected and
$\Gamma\backslash G/K$ is closed and aspherical. Duality and homological
Shapiro identify
\[
 H^j(\Gamma,\mathcal I_HE)\simeq H_{m-j}(\Gamma,\mathcal I_HE)
                              \simeq H_{m-j}(H,E).
\]
The aspherical cover has dimension $m$, giving vanishing above $m$ too.
\end{proof}

The conclusion in degree $m-2$ passes to directed unions of the indicated
modules by the bar complex. Examples include finite-rank free abelian
modules with action through a finite group $F$, via the embedding
$v\mapsto(g\mapsto g^{-1}v)$ into copies of $\Z[F]$. In particular,
an infinite-index subgroup of a torsion-free irreducible uniform lattice
in $\mathrm{PSL}_2(\R)^3$ has zero fourth integral homology. Such a
subgroup cannot be a four-dimensional Poincar\'e duality group, since its
orientation subgroup would have a fundamental class.

\subsection{A uniform estimate on infinite covers}

Use one orientation of each simplex throughout. Subscript $c$ denotes
finite cellular support and $\|\cdot\|_p$ on cochains uses counting
measure.

\begin{proposition}\label{geo:compact}
Let $X$ be a finite connected simplicial complex with fundamental group
as in~\ref{geo:real}. For $j=1$, or for $j=2$ if $r\ge3$ and
$H_2(\widetilde X;\R)=0$, every connected infinite cover $Y$ satisfies
\[
 z\in Z_c^j(Y;\Z)\ \Longrightarrow\
 z=da,\quad a\in C_c^{j-1}(Y;\Z),\qquad
 \|a\|_1\le C_X\|z\|_1.
\]
\end{proposition}

\begin{proof}
Group the lifts of each base simplex by the sheet set $D$. The summable
real cochain complex is the cellular complex on $X$ with coefficients
in $\ell^1(D;\R)$. The same description holds for a unitary line system
on $Y$, with a monomial action on $\ell^1(D;\C)$ given by parallel
transport. In either case the differentials are finite matrices of
group-ring elements after choosing lifts and trivializations.
The augmented chains of $\widetilde X$ over the coefficient field are
exact through degree $j$ by simple connectivity and the stated homology
condition, so this complex computes group cohomology in that range.

By Theorem~\ref{geo:coeff} every summable cocycle in these degrees has a
summable primitive of norm at most a constant times its norm. Indeed,
apply the open mapping theorem to the differential onto the closed space
of cocycles. The bound is uniform over covers and line systems. Otherwise
take a countable sequence violating successive bounds and use the
$\ell^1$-sum of the modules over the disjoint union of their sheet sets.
Theorem~\ref{geo:coeff} still applies, and projecting a primitive onto
one summand is contractive.

Take a real primitive $u$ of $z$ with this bound. For $j=1$ its fractional
part is constant on the connected cover, hence zero by summability.
For $j=2$ use edge transports $a_{xy}=\exp(2\pi i u(xy))$ from $x$ to
$y$. They give a flat line system because $du$ is integral. With
$d_aw(xy)=a_{xy}w(x)-w(y)$ the twisted differential of the formal constant
section is the summable cocycle $a_{xy}-1$. The uniform degree-one bound
gives a summable $w$ with this differential and
$\|w\|_1\le 2\pi C_X'\|u\|_1$. The parallel section $\mathbf 1-w$ has
modulus one, and its principal argument $2\pi v$ satisfies
$\|v\|_1\le C\|w\|_1$. Thus $u-dv$ is integral, summable and of controlled
norm, as required.
\end{proof}
\section{Hamming expansion and integral mass on finite covers}\label{geo:finite}

Let $X$ be a finite connected simplicial complex. Throughout this section
we assume that $\Gamma=\pi_1(X)$ has Kazhdan's property~(T) or satisfies
one of the lattice hypotheses~\ref{geo:real}, \ref{geo:local}. All
covers $Y\to X$ are connected and finite, of degree $N$. Write
$|b|_0=|\supp b|$ for the number of simplices where a cochain is nonzero,
regardless of the size of its values. Put $B^0$ equal to the constants
and $B^j=dC^{j-1}$ for $j>0$, with the same coefficients as the cochain.

\begin{theorem}[Hamming expansion]\label{geo:R}
There is a constant $C_X$ such that on every such cover, for every
torsion-free abelian group $A$ and $j=0,1$,
\begin{equation}\label{geo:hamming}
             \min_{a\in B^j(Y;A)} |b-a|_0\le C_X|db|_0,
                    \qquad b\in C^j(Y;A).
\end{equation}
For real coefficients and $1\le p\le2$ one also has
\begin{equation}\label{geo:mass}
             \min_{a\in B^j(Y;\R)} \|b-a\|_p^p
                         \le C_{X,p}\|db\|_p^p.
\end{equation}
For $p=1$ the latter holds with integral cochains and integral
coboundaries.
\end{theorem}

Bader--Sauer proved the integral mass estimate for groups with property~(T)
using real expansion and total unimodularity
\cite[Theorems~2.12--2.13]{geomBSW}. The support estimate will allow us to count
the simplices hit by a continuous map without bounding the multiplicities
of the intersections. The restriction on coefficients enters when we
continue a local estimate for circle-valued equations over the entire
character group of the labels. The passage back from phases to discrete
labels will use an averaged multiplicativity estimate.

\subsection{The scalar spectral input}

Collapse a spanning tree of $X$ to obtain a presentation
$\langle S\mid\mathcal R\rangle$ with one generator per remaining edge
and one relator per triangle, retaining repetitions. We use left actions,
so the rightmost letter of a word acts first. The sheets form a finite
transitive $\Gamma$-set $\Omega$. On the sheets alone use uniform
probability, denoting mean by $\mathbb E$ and the corresponding norms by
$\|\cdot\|_{L^p}$. Write $(P_s v)(sx)=v(x)$. We have
\begin{equation}\label{geo:scalar}
 \|v-\mathbb Ev\|_{L^2}^2\le C\sum_{s\in S}\|P_sv-v\|_{L^2}^2
\end{equation}
uniformly in $\Omega$. For property~(T) this is immediate. In the lattice
cases we need the stronger assertion
\begin{equation}\label{geo:inducedgap}
      I^2 L^2_0(\Omega)\quad\text{has a common gap on each factor.}
\end{equation}
This is Proposition~\ref{prop:orbits}(1). It implies
\eqref{geo:scalar}, since almost invariant unit vectors on the sheets
would give almost invariant constant fields for each fixed average by
dominated convergence in the induction formula. In particular $\Gamma$
has finite abelianization. Otherwise finite generation would give a
quotient onto $\Z$, and the first Fourier modes on the cyclic quotients
of increasing order would contradict \eqref{geo:scalar}.

Fix a free ultrafilter $\omega$ on $\N$. For any sequence of these sheet
sets let
\[
              H_0=\prod_\omega L^2_0(\Omega_n)
\]
with the permutation action $P$. Here and below Banach ultraproducts
use norm-bounded sequences modulo sequences whose norms tend to zero
along $\omega$. In the lattice cases the bounds in \eqref{geo:inducedgap}
persist on $I^2 H_0$. To see this, test the induced average between
fields $\varphi\otimes[v_n]$ and $\chi\otimes[w_n]$ with
$\varphi,\chi\in L^2(G/\Gamma)$. After partitioning by the values
$\gamma$ of the induction cocycle, the coefficient is a sum
\[
 \sum_{\gamma\in\Gamma} t_\gamma
     \lim_\omega\langle P_n(\gamma)v_n,w_n\rangle,\qquad
 \sum_\gamma |t_\gamma|\le\|\varphi\|_2\|\chi\|_2.
\]
The bound follows from Cauchy--Schwarz on the base and averaging.
Truncation commutes with the ultralimit, and inner products of finite
sums of such fields also pass to the limit. Density gives the norm
bound on all of $I^2H_0$.

We record a consequence used repeatedly below. If a unitary
$\Gamma$-module $W$ admits an equivariant, norm-preserving,
$1$-Lipschitz map $W\to H_0$, then
\begin{equation}\label{geo:first}
                              H^1(\Gamma,W)=0 .
\end{equation}
Indeed, in the lattice cases apply the map pointwise to induced fields.
Almost invariant vectors for a factor would contradict the preceding
bound. Apply Lemma~\ref{geo:banach} for $p=2$ on the separable invariant
span of the values of a given cocycle. In the property~(T) case
\eqref{geo:first} holds for every unitary module by the Hilbert fixed
point theorem. The map to $H_0$ need not be linear.

\subsection{A local inequality for phases}

Choose $a_s(x)\in\mathbb T=\{z\in\C:|z|=1\}$ for $s\in S$, $x\in\Omega$.
The unitaries $(U_s v)(sx)=a_s(x)v(x)$ represent the free group.
Each $r\in\mathcal R$ acts by multiplication by a function $a_r$. Put
\[
 E(a)=\min_{u\colon\Omega\to\mathbb T}
         \sum_s\|U_su-u\|_{L^2}^2,\qquad
 D(a)=\sum_{r\in\mathcal R}\|a_r-1\|_{L^2}^2 .
\]
Both are continuous on each fixed space of labels by compactness, and
conjugating all transports by vertex phases preserves them.

\begin{lemma}\label{geo:phase}
There exist $\eps_0>0$ and $C_0<\infty$, independent of the cover, such
that
\[
                       E(a)\le\eps_0\ \Longrightarrow\ E(a)\le C_0D(a).
\]
\end{lemma}

\begin{proof}
Suppose instead that $0<e_n=E(a_n)\to0$ and $D(a_n)=o(e_n)$. Gauge by a
minimizer so that $\mathbf 1$ attains $e_n$. In
$\mathcal H=\prod_\omega L^2(\Omega_n)$ let $\mathcal K$ be the closure
of the vectors having representatives of uniformly bounded $L^2$ norm
with $\|v_n\|_\infty\le C_v e_n^{-1/2}$. It reduces all monomial
generators. Each relator acts trivially there, since on these
representatives the displacement is at most
$C_v(D(a_n)/e_n)^{1/2}$. Thus we have a unitary representation $U$ of
$\Gamma$ on $\mathcal K$. The vectors
\[
                   c(w)=\left[\frac{U_{n,w}\mathbf 1-\mathbf 1}
                                              {\sqrt{e_n}}\right]
\]
belong to $\mathcal K$ for every word $w$, by the pointwise bound
$2/\sqrt{e_n}$ and the $L^2$ bound $|w|$ obtained by telescoping.
They form a cocycle vanishing on the relators, hence on their normal
closure, and descend to $\Gamma$.

To show that $c$ is a coboundary, split off the closure $\mathcal B$
of the vectors with uniformly $L^\infty$-bounded representatives.
On $\mathcal B$ the actions $U$ and $P$ agree, since
$\|a_{n,s}-1\|_{L^2}\le\sqrt{e_n}$. The constants have zero first
cohomology by finite abelianization and
$\mathcal B\ominus\C\mathbf 1$ is a subrepresentation of $H_0$.
For $v=[v_n]\in\mathcal K\ominus\mathcal B$, the class of
$\operatorname{sgn}(v_n)$ belongs to $\mathcal B$, where the sign is
the unit phase off zero and zero at zero. Consequently
$\lim_\omega\mathbb E|v_n|=0$, so $[|v_n|]\in H_0$ by subtracting
the means. This modulus map is equivariant from $U$ to $P$, norm
preserving and $1$-Lipschitz. Apply \eqref{geo:first} on both summands.

Write $c(s)=U_sv-v$ and take representatives $v_n$ of $v$. For
$w_n=\mathbf 1-\sqrt{e_n}v_n$ we have
\[
                  \sum_s\|U_{n,s}w_n-w_n\|_{L^2}^2=o_\omega(e_n).
\]
The permutation displacements of $|w_n|$ are no larger. By
\eqref{geo:scalar}, for $m_n=\mathbb E|w_n|\to_\omega1$,
$\||w_n|-m_n\|_{L^2}=o_\omega(\sqrt{e_n})$. Set $u_n=w_n/|w_n|$
off the zeros and $u_n=1$ there. Thus
$\|w_n-m_nu_n\|_{L^2}=o_\omega(\sqrt{e_n})$. The energy of $u_n$
is $o_\omega(e_n)$, contradicting the minimum.
\end{proof}

\subsection{Recovering discrete labels}

\begin{proof}[Proof of \eqref{geo:hamming}]
First let $j=1$. Subtract a vertex coboundary making $b$ zero on the
lifted trees. The remaining labels $b_s(x)$ generate a finitely
generated torsion-free abelian subgroup $B\le A$. Its dual
$K=\widehat B$ is a connected torus, possibly a point. For $t\in K$
put $a_s(t,x)=t(b_s(x))$ and $\delta=|db|_0/N$. Every relator weight
is one wherever the corresponding triangle sum vanishes. Hence
$D(a(t))\le4\delta$ for all $t$.

If $4C_0\delta<\eps_0$, the continuous function $E(a(t))$ equals zero
at the trivial character and by Lemma~\ref{geo:phase} cannot take the
value $\eps_0$. Thus $E(a(t))\le4C_0\delta$ everywhere. For larger
$\delta$ use $E\le4|S|$. Choose minimizers $u_t$ measurably, for
instance by successive finite closed subdivisions of the phase torus
of shrinking diameters, always taking the first subcell meeting the
compact minimizing set. The feasibility tests are closed conditions
on $t$ by compactness. Then
\begin{equation}\label{geo:phases}
      \sum_s\mathbb E_x|u_t(sx)-t(b_s(x))u_t(x)|^2\le C_1\delta.
\end{equation}
Here and below constants are independent of the number of labels and
of the dimension of $K$.

For $t,t'\in K$ put
$z(x)=u_t(x)u_{t'}(x)\overline{u_{tt'}(x)}$. The three transports
cancel. The triangle inequality in \eqref{geo:phases} followed by
\eqref{geo:scalar} gives
$\mathbb E_{x,y}|z(x)-z(y)|^2\le C_2\delta$ for independent uniform
sheets. Integrating against Haar probability in both characters, we may
fix $y$ such that $F_x(t)=u_t(x)\overline{u_t(y)}$ satisfies
\[
 \mathbb E_x\int_{K^2}|F_x(t)F_x(t')-F_x(tt')|^2\,dt\,dt'\le C_2\delta .
\]
For a measurable $F\colon K\to\mathbb T$ the integral on the left
without the expectation equals
\[
 2-2\sum_{\beta\in B}|\widehat F(\beta)|^2\Re\widehat F(\beta)
  =\sum_{\beta\in B}|\widehat F(\beta)|^2
                \int_K |F(t)-t(\beta)|^2\,dt,
\]
by convolution and Parseval, with
$\widehat F(\beta)=\int F(t)\overline{t(\beta)}\,dt$.
The weights sum to one, so for each $x$ choose $\beta_x$ making the
last integral at most the corresponding average. Substituting in
\eqref{geo:phases} after multiplying by $\overline{u_t(y)}$, and using
invariance of sheet counting and orthogonality of characters, gives
\[
 \begin{aligned}
 2\sum_s\Pr_x[\beta_{sx}-\beta_x\ne b_s(x)]
 &=\sum_s\mathbb E_x\int_K
       |t(\beta_{sx})-t(b_s(x)+\beta_x)|^2\,dt\\
 &\le C_3\delta .
 \end{aligned}
\]
Use $\beta_x$ constantly on the lifted tree indexed by $x$, and restore
the initial coboundary.

In degree zero, apply \eqref{geo:scalar} to the indicators of the
label classes at the roots of the lifted trees and sum. The probability
of unequal independent labels, $1-\sum_i p_i^2$ for class frequencies
$p_i$, dominates $1-\max_i p_i$. A disagreement between roots joined
by a generator requires one disagreement on the two tree paths or the
generator edge. Each edge occurs in boundedly many such tests. The
same bound on tree paths controls the discrepancies of all vertices
from their respective roots. This proves \eqref{geo:hamming}.
\end{proof}

\subsection{Estimating mass by word sums}

An additional argument is needed for unbounded multiplicities. We first
bound the sum along any word, retaining a word-independent bound on
the term that survives when the relator sums tend to zero.

\begin{proof}[Proof of \eqref{geo:mass}]
Use real labels on the presentation. Write $b_w(x)$ for the oriented sum
along the lift of $w$ starting on $x$. Let $a_s(t,x)=\exp(itb_s(x))$.
By continuation on the segment from zero to $t$ in Lemma~\ref{geo:phase},
using $E\le4|S|$ if the supremum is at least $\eps_0/C_0$, we have
\[
 E(a(t))\le C\sup_{|z|\le |t|}D(a(z))
 \le C'\sum_{r\in\mathcal R}\mathbb E_x\min(1,t^2|b_r(x)|^2).
\]
For a minimizing phase $u$ its ordinary generator displacements have
squared sum at most $2E(a(t))+2\sum_s\|a_s(t)-1\|_{L^2}^2$.
By \eqref{geo:scalar} this controls
$\|P_wu-u\|_{L^2}^2\le4\|u-\mathbb Eu\|_{L^2}^2$ for every $w$,
whereas $\|U_wu-u\|_{L^2}\le|w|\sqrt{E(a(t))}$. Comparing the
displacements and using $|u|=1$ yields
\[
 \begin{aligned}
 \mathbb E_x|e^{itb_w(x)}-1|^2
 &\le C\sum_s\mathbb E_x |e^{itb_s(x)}-1|^2\\
 &\quad+C(1+|w|^2)\sum_r\mathbb E_x\min(1,t^2|b_r(x)|^2).
 \end{aligned}
\]
For $1\le p<2$ integrate on $(0,\infty)$ against $t^{-1-p}\,dt$.
The integrals for a scalar label $b$ on either side are positive constant
multiples of $|b|^p$ by scaling, since the integrands before weighting
are bounded and vanish quadratically at zero. For $p=2$ divide by $t^2$
and let $t\to0$. Thus
\begin{equation}\label{geo:words}
 \|b_w\|_{L^p}^p\le C_p\left(\sum_s\|b_s\|_{L^p}^p+
                       (1+|w|^2)\sum_r\|b_r\|_{L^p}^p\right).
\end{equation}

A uniform estimate for the presentation implies the simplicial estimate
by the tree normalization, since the relator sums are exactly the
triangle sums and vertex potentials on sheets extend constantly along
the trees. If that estimate fails, scale a sequence of presentation
cochains to distance one from gradients in the $\ell^p$ sum of the
sheet $L^p$ norms. Subtracting near-minimizing gradients, arrange that
their norms are at most two and their relator sums tend to zero.
In $\prod_\omega L^p(\Omega_n;\R)$ the classes
$c(w)=[P_{n,w} b_{n,w}]$ form a cocycle in the ending sheet coordinate.
Indeed $b_{uv}(x)=b_v(x)+b_u(vx)$, and the relators have zero class.
For each fixed word the second term of \eqref{geo:words} disappears
in the limit. Thus $c$ is bounded on the whole group.

The associated affine action has a fixed point by uniform convexity for
$p>1$. For $p=1$ use the bounded orbit theorem of Bader--Gelander--Monod
\cite{geomBGM}. The ultraproduct is an abstract $L^1$-space, and we
may restrict to the invariant separable closed sublattice generated by
the cocycle values \cite[Theorem~2.3 and Lemma~2.4]{BBBS}.
Writing $c(s)=v-P_sv$ and lifting $v$ gives gradients approximating
all generator labels along $\omega$, contrary to distance one.

For integral $b$ and $p=1$, round a minimizing real potential $v$ to
$\lfloor v+t\rfloor$ with one common $t$ uniform on $[0,1]$. On each
edge the rounded difference takes only the floor and ceiling of the real
difference, with the correct expectation. The residual from the integral
label therefore keeps its weak sign and its expected absolute value.
Some rounding gives the required bound.

Finally, in degree zero use the edge expansion for sets from
\eqref{geo:hamming}. For a real function subtract a median and take
either the positive or negative part $h$, each supported on at most
half the vertices. Integrating the set inequality for $\{h^p>t\}$
gives
\[
 \sum_x h(x)^p\le C\sum_{xy}|h(x)^p-h(y)^p|
            \le C_p\|dh\|_p\|h\|_p^{p-1},
\]
by bounded valency and H\"older's inequality, with the direct first
inequality sufficing at $p=1$. Sum the estimates for the two parts.
An integral median is available for integral labels.
\end{proof}

\subsection{Local control near an arbitrary flat labeling}

Let $B$ be any group and assign labels $b(xy)\in B$ to oriented edges,
with $b(yx)=b(xy)^{-1}$. Products along paths are taken with the last
edge on the left. Write $D_0(b)$ for the number of triangles with
nonidentity holonomy. For a flat labeling $b'$ define
\[
 e(b,b')=\min_{u\colon Y(0)\to B}
  \#\{xy:b(xy)\ne u(y)b'(xy)u(x)^{-1}\}.
\]
Here $Y(k)$ denotes the set of $k$-simplices. We use the discrete metric
on $B$, so in a permutation group an entire permutation is one label.
For triangulations of compact octonionic hyperbolic manifolds,
Fr{\k a}czyk--Lowe~\cite[Theorem~1.21]{geomFLold} state a global
nonabelian Cheeger inequality on finite covers with arbitrary group
coefficients. Here we work locally around any specified flat class.
Chapman--Lubotzky \cite[\S4]{geomCL} derive large cosystoles for connected
permutation cocycles from property~$\tau$. The following estimate allows
errors in the triangle equations and compares with an arbitrary fixed
gauge class.

\begin{proposition}\label{geo:flat}
Under the assumptions of Theorem~\ref{geo:R} there are $c,C>0$
depending only on $X$ such that
\[
                  e(b,b')\le cN\ \Longrightarrow\ e(b,b')\le C D_0(b).
\]
This holds also for distance to the union of all flat classes. Distinct
flat classes are separated by more than $cN$ edges.
\end{proposition}

\begin{proof}
Normalize both labelings on the trees. The optimal number of
disagreements on the presentation is at least the original minimum,
since sheet gauges extend along the trees. It is at most a fixed
multiple of that minimum. Indeed after an optimal comparison on $Y$,
normalize both labelings using the same initial gauge at each root.
A disagreement on a generator requires a discrepancy on its edge or one
of its two tree paths. Each edge participates in boundedly many tests,
and the number of nonflat triangles is unchanged.

In a counterexample sequence make the optimal presentation comparison
the identity by a gauge. The number of discrepancies divided by $N_n$
is then $e_n>0$ tending to zero with $D_0(b_n)/N_n=o(e_n)$.
Take free group representations $U_n$ on
$L^2(\Omega_n;\ell^2(B_n))$ with sheet permutations and edge transports
\[
                   \delta_h\longmapsto
                 \delta_{b_{n,s}(x)\,h\,b'_{n,s}(x)^{-1}} .
\]
For the constant field $\xi_n=\delta_1$ the squared generator
displacements sum to $2e_n$.

In the Hilbert ultraproduct take the closure of vectors with
representatives supported on sheet sets of probability $O(e_n)$
and pointwise norm $O(e_n^{-1/2})$. This linear subspace reduces the
generators. Each relator acts trivially on it, since $b'_n$ is flat and
the other holonomy differs from the identity on $o(e_n)$ of the sheets.
For every fixed word the vectors
$[(U_{n,w}\xi_n-\xi_n)/\sqrt{e_n}]$ lie in this subspace by telescoping
and give a cocycle on $\Gamma$. Pointwise Hilbert norm gives an
equivariant norm-preserving $1$-Lipschitz map into $H_0$, by
Cauchy--Schwarz on the small supports and then closure.
By \eqref{geo:first} the cocycle is a coboundary.

Subtracting $\sqrt{e_n}$ times representatives of a primitive from
$\xi_n$ gives $w_n$ with squared energy $o_\omega(e_n)$ and
$\|w_n-\xi_n\|_{L^2}=O(\sqrt{e_n})$. Distance from $w_n(x)$ to the set
of basis vectors has mean $O(\sqrt{e_n})$ and variance $o_\omega(e_n)$
by \eqref{geo:scalar}, since transports permute this set. Thus except
on $o_\omega(e_n)$ of the sheets there is a unique basis vector within
$1/4$. Round to it and use any basis vector elsewhere. All but
$o_\omega(e_n)$ of the edge tests have displacement less than $1/2$
before rounding. With two good endpoints the rounded vectors agree
after transport, by their $\sqrt2$ separation. Their indices give a
gauge with $o_\omega(e_n)N_n$ discrepancies, a contradiction. The last
two assertions follow by taking a closest flat class and by setting
$D_0(b)=0$, respectively.
\end{proof}
\section{Small integral fillings in degree two}\label{geo:small}

The passage from real to integral cochains in higher degrees is one
of the issues raised in \cite[Theorems~100--101 and Question~104]{Survey}.
Here the smallness of the cochain has two uses. It places the limiting
cocycle in a part of an $L^1$-space with a spectral gap, and it makes
a real primitive accessible to the local phase inequality.

\begin{theorem}\label{geo:U}
Let $X$ be a finite connected simplicial complex with
$H_2(\widetilde X;\R)=0$. Assume one of the following.
\begin{itemize}
\item $\Gamma=\pi_1(X)$ has property~(T), and $H^2(\Gamma,V)=0$ for
every linear isometric representation on an $L^1$-space with
$V^\Gamma=0$.
\item $\Gamma$ satisfies~\ref{geo:real} or~\ref{geo:local} with $r\ge3$.
\end{itemize}
There are $\eps>0$ and $C<\infty$ depending only on $X$ such that on
every connected $N$-sheeted finite cover $Y$,
\begin{equation}\label{geo:smallmass}
 \|b\|_1\le\eps N\quad\Longrightarrow\quad
 \min_{a\in C^1(Y;\Z)}\|b-da\|_1\le C\|db\|_1,\qquad b\in C^2(Y;\Z).
\end{equation}
In particular every cocycle representing a nonzero integral class in
degree two, including a torsion class, has mass greater than $\eps N$.
\end{theorem}

The first hypothesis follows from $(T_2)_{L^1}$ in the convention that
inclusion of invariants induces isomorphisms through degree two
\cite[discussion following Corollary~12]{Survey}. Indeed an infinite
abelianization would yield a quotient onto $\Z$. On $\ell^1(\Z)$ with
the shift, the cocycle taking $1$ to $\delta_0$ pulls back to a
nontrivial cocycle, by summing coordinates, despite absence of invariant
vectors. Thus the abelianization is finite. The inclusion hypothesis
now gives vanishing in degree one for all $L^1$ representations,
equivalent to property~(T) by \cite{geomBGM}. The topological assumption
on $X$ holds in particular if $\pi_2(X)=0$ by Hurewicz.

\subsection{The part of the ultraproduct concentrated on small sets}

For transitive sheet sets $\Omega_n$ let $L$ be the closure in
$\prod_\omega L^1(\Omega_n)$ of classes with representatives supported
on sets of probability tending to zero along $\omega$. These classes
are closed under sums and lattice operations, so $L$ is a closed
sublattice and an abstract $L^1$-space. The action is by permutations.

\begin{lemma}\label{geo:sparse}
Under the hypotheses of Theorem~\ref{geo:U}, $H^2(\Gamma,L)=0$. In the
lattice cases $H^j(\Gamma,L)=0$ for all $0\le j<r$.
\end{lemma}

\begin{proof}
The equivariant map
\[
 \Phi([v_n])=[|v_n|^{1/2}],\qquad
 \|\Phi(v)-\Phi(w)\|_2^2\le\|v-w\|_1,\qquad
 \|\Phi(v)\|_2^2=\|v\|_1
\]
lands in $H_0$ of Section~\ref{geo:finite}. Indeed the mean of the
square root is at most
$\Pr[\supp v_n]^{1/2}\|v_n\|_{L^1}^{1/2}$ on the defining sequences,
and one then uses closure. In particular $L^\Gamma=0$ by
\eqref{geo:scalar}. In the lattice cases $\Phi$ applied pointwise to
induced sections satisfies the same inequalities from $I^1L$ into
$I^2 H_0$. By \eqref{geo:inducedgap} and its ultraproduct version, each
factor has a gap on $I^1L$.
For any given cocycle use the separable closed invariant sublattice
generated by its countably many values, which is an $L^1$-space by
\cite[Theorem~2.3 and Lemma~2.4]{BBBS}. Apply the first hypothesis of
Theorem~\ref{geo:U} or Lemma~\ref{geo:banach}, respectively.
\end{proof}

\subsection{An integral correction}

For $u\in C^1(Y;\R)$ of sufficiently small $\|u\|_1/N$, there exists
$v\in C^0(Y;\R)$ with
\begin{equation}\label{geo:round}
 \sum_e\dist(u(e)-dv(e),\Z)^2\le C_X
                      \sum_\tau\dist(du(\tau),\Z)^2 ,
\end{equation}
where $e$ ranges over edges and $\tau$ over triangles. Indeed normalize
$u$ to zero along the lifted trees. Its mass increases by at most a fixed
factor since the tree paths have bounded congestion. With weights
$\exp(2\pi i u)$ comparison to the constant phase gives
$E\le C_X\|u\|_1/N$, using $|e^{2\pi it}-1|^2\le C|t|$.
The relator defect $D$ is bounded by a fixed multiple of the sum on
the right divided by $N$. Apply Lemma~\ref{geo:phase}, extend the
minimizing phases constantly along the lifted trees and take arguments
divided by $2\pi$. Undoing the tree gauge and using comparability of
chord length with distance modulo integers gives \eqref{geo:round}.

\begin{proof}[Proof of Theorem~\ref{geo:U}]
If the assertion fails, violate \eqref{geo:smallmass} with
$\eps=1/n$, $C=n$ and then minimize mass modulo integral coboundaries.
Subtracting an integral coboundary preserves $db_n$ and the
distance to $B^2$. The minimum exists by integrality and the
resulting cochains satisfy
\[
 0<t_n=\|b_n\|_1=\dist_1(b_n,B^2(Y_n;\Z)),\qquad
 t_n/N_n\to0,\qquad \|db_n\|_1/t_n\to0.
\]
Since $|b_n|_0\le t_n$, grouping by base simplices gives a tuple
$b_n/(t_n/N_n)$ of bounded $L^1$ norms supported on vanishing fractions
of the sheets. Its class is a cocycle with coefficients in $L$, since
the differentials are fixed finite group-ring matrices. More explicitly, if $\sigma$ runs through the oriented base
two-simplices and $b_{n,\sigma}$ is the function on the sheets
attached to $\sigma$, then
\[
 \sum_\sigma\left\|\frac{N_n}{t_n}b_{n,\sigma}\right\|_{L^1(\Omega_n)}=1,
 \qquad
 \sum_\sigma\Pr\{b_{n,\sigma}\ne0\}\le t_n/N_n .
\]
The corresponding norm sum in degree three for the differential
is $\|db_n\|_1/t_n$. This is why both small mass and the integral
coefficient group enter the construction. As in
Proposition~\ref{geo:compact}, the universal cover hypothesis gives
a resolution through degree two over $\R$. By Lemma~\ref{geo:sparse}
there is a primitive with values in $L$. Its finitely many base
coordinates have representatives bounded in probability $L^1$
norm. Taking real parts and multiplying by $t_n/N_n$ to return to
counting measure gives
\[
 \|u_n\|_1=O(t_n),\qquad r_n=b_n-du_n,\qquad
                           \|r_n\|_1=o_\omega(t_n).
\]
This normalization also works in any degree $1\le j<r$ in the lattice
cases for real cochains of support $o(N)$ with
$\|db\|_1=o(\|b\|_1)$, provided $\widetilde X$ is real-acyclic through
degree $j$. It gives distance $o(\|b\|_1)$ to real coboundaries,
by applying the argument on any subsequence violating this conclusion.

Apply \eqref{geo:round} and choose an integral cochain $a_n$ nearest
coordinatewise to $u_n-dv_n$. With $h_n=u_n-dv_n-a_n$ we have
\[
                 \|h_n\|_2^2\le C_X\|r_n\|_1,
\]
since $\dist(du_n(\tau),\Z)^2\le |r_n(\tau)|$. Now the integral cochain
$z_n=b_n-da_n=r_n+dh_n$ satisfies
\[
          \|z_n\|_1\le2\|r_n\|_1+4\|dh_n\|_2^2
                    \le C_X'\|r_n\|_1 .
\]
Indeed at entries where $|r_n|\ge|z_n|/2$ use the first term. Else
$|z_n|\le |z_n|^2\le4|dh_n|^2$ by integrality. The second inequality
uses bounded incidence numbers. This contradicts minimality of $t_n$.
\end{proof}

The global support inequality in Theorem~\ref{geo:R} is in degree one.
The small mass hypothesis and the degree in \eqref{geo:smallmass}
are important in comparing with other expansion results. For instance
Kielak--Nowak \cite{geomKN} show that uniform cocycle expansion in
degree $m-2$ along a residual chain of covers of a compact triangulated
$m$-manifold forces hyperbolicity of the fundamental group.
\section{Topological overlap and a continuous waist}\label{geo:overlap}

We use the support bound to prove the finite-complex, connected-cover
form of Bader--Sauer's Conjecture~103 \cite{Survey}, as well as its
extension to the lattice cases of Theorem~\ref{geo:R}. Connectedness
of the covers is essential, since the images of disjoint components in
the plane can be translated apart.

\begin{theorem}[Topological overlap]\label{geo:S}
Let $X$ be a finite connected two-dimensional simplicial complex with
fundamental group as in Theorem~\ref{geo:R}. There exists $c_X>0$ such
that for every connected finite cover $Y$ and continuous
$f\colon Y\to\R^2$, some point belongs to the images of at least
$c_X|Y(2)|$ distinct triangles. The same assertion holds with target
any fixed closed connected oriented surface.
\end{theorem}

For $q\ge0$ define the content at scale $r_0$ of a subset $E$ of a
metric space by
\[
 \mathcal C^q_{r_0}(E)=
 \inf\left\{\sum_j r_j^q:
         E\subseteq\bigcup_j B(x_j,r_j),\quad 0<r_j\le r_0\right\}
\]
using countable covers by open balls. For $q=0$ each ball costs one.
The fixed upper scale keeps the estimate local even on covers whose
diameters grow only logarithmically in their volumes.

\begin{theorem}[Continuous waist in codimension two]\label{geo:T}
Let $M$ be a closed connected Riemannian $m$-manifold, $m\ge2$, with
fundamental group as in Theorem~\ref{geo:R}. For target $D=\R^2$ or
a fixed closed connected oriented surface there are $r_0,c>0$ such
that for every connected finite Riemannian cover $Y\to M$ and every
continuous $f\colon Y\to D$, some $y$ satisfies
\[
                    \mathcal C^{m-2}_{r_0}(f^{-1}(y))\ge c\vol(Y).
\]
In particular the same lower bound up to a dimensional constant holds
for $\mathcal H^{m-2}$ on this fiber.
\end{theorem}

For property~(T), Bader--Sauer \cite{geomBSW} obtain a waist bound for
real analytic maps, and Sauer \cite{geomSauer} states the smooth-map
conclusion. Here we allow all continuous maps and estimate content at a
scale independent of the cover. There is no orientation hypothesis on
the source. The new geometric step is to perturb the source simplices
by a family depending on the target point, so that the test domains
at every stage have dimension two.

\subsection{A cochain obstruction in arbitrary dimension}

We give the argument also for integral mass, to be used in the next
section. It follows the filling method of Gromov in the form developed
by Dotterrer--Kaufman--Wagner \cite[Theorem~8 and Remarks~18]{geomDKW}.
We obtain the chain identities directly from a relative diagonal
cocycle, and arrange the first fillings so that a local inequality
suffices in the highest degree.

Let $D$ be a triangulated closed connected oriented $d$-manifold,
$d\ge1$, with fundamental cycle $[D]$. Let $Y$ be a connected finite
complex with at least $N$ vertices. Use integral cochains and let
$\nu$ denote either support size or counting $\ell^1$ norm.

\begin{lemma}\label{geo:obstruction}
Suppose one of the following holds with fixed $C\ge1$, $\alpha>0$.
\begin{enumerate}[label={\rm(\alph*)}]
\item For $0\le j<d$ every $(j+1)$-coboundary $a$ has a primitive $b$
with $\nu(b)\le C\nu(a)$. For $1\le j<d$ every $j$-cocycle of size
$\nu<\alpha N$ is exact.
\item For $0\le j<d$ one has
\[
              \min_{a\in B^j(Y;\Z)}\nu(b-a)\le C\nu(db)
\]
for all $j$-cochains when $j<d-1$, and whenever $\nu(b)\le\alpha N$
when $j=d-1$.
\end{enumerate}
If homomorphisms $A_i\colon C_i(D;\Z)\to C^{d-i}(Y;\Z)$ satisfy
\begin{equation}\label{geo:chain}
 dA_i=A_{i-1}\partial\quad(1\le i\le d),\qquad
                          A_d([D])=\mathbf 1 ,
\end{equation}
then some simplex $\sigma$ of $D$ satisfies $\nu(A_i(\sigma))\ge\eta N$
for $i=\dim\sigma$ and a constant $\eta>0$ depending only on
$C,\alpha,d$.
\end{lemma}

\begin{proof}
Suppose all sizes are less than $\eta N$. Fix a root vertex $o$ in $D$.
We first construct
\[
          dh_0(v)=A_0(v)-A_0(o),\qquad \nu(h_0(v))\le2C\eta N .
\]
In (a) the difference is exact by following any edge path from $o$ to
$v$ and using \eqref{geo:chain}. In (b) start with $h_0(o)=0$ and
proceed along a spanning tree. At a tree edge $e:v\to w$ directed away
from $o$, form $b=h_0(v)+A_1(e)$. Its differential is
$A_0(w)-A_0(o)$ and $\nu(b)\le(2C+1)\eta N$. Taking
$(2C+1)\eta<\alpha$ permits application of (b). Subtract a coboundary
(a constant if $d=1$) to obtain $h_0(w)$ with the required bound.
This renews the bound at every vertex, independently of the tree
diameter.

Extend the choices linearly. For $1\le i\le d$ form on each $i$-simplex
$\sigma$ the residual
\[
                     A_i(\sigma)-h_{i-1}(\partial\sigma).
\]
It is closed by \eqref{geo:chain} and the preceding filling identity,
using cancellation of the two root terms for $i=1$. With
$b_0=2$ and $b_i=1+(i+1)Cb_{i-1}$ its size is at most $b_i\eta N$.
For $i<d$ choose $b_i\eta<\alpha$. Then the residual is exact, by (a)
or by applying (b) to the closed cochain. In either case choose a
primitive $h_i(\sigma)$ of size at most $Cb_i\eta N$. In (b) this
uses the global estimate one degree lower, applied to any primitive.
At $i=d$ the residual is constant, hence zero if $b_d\eta<1$.
Summing over $[D]$ contradicts \eqref{geo:chain}.
\end{proof}

For a continuous map $F\colon Y\times D\to D$ assume
$y\mapsto F(x,y)$ is null-homotopic at each vertex $x$ of $Y$.
Take a relative integral singular cocycle of degree $d$ representing the
Thom class of the diagonal in
$(D\times D,(D\times D)\setminus\Delta)$, with sign chosen so that
its restriction to $\{p\}\times D$ evaluates to one. Pull it back by
$(F,\operatorname{pr}_2)$ to a cocycle $\gamma$ and put
\[
 I_i(\sigma)(\tau)=\gamma(\tau\times\sigma),
      \qquad \dim\sigma=i,\quad \dim\tau=d-i.
\]
Here the product uses the singular chain cross product of consistently
ordered simplices, extended with orientation signs. The product boundary
formula gives $d I_i=(-1)^{d-i} I_{i-1}\partial$. Set
$A_i=\epsilon_i I_i$ with $\epsilon_d=1$ and
$\epsilon_{i-1}=(-1)^{d-i}\epsilon_i$. Then \eqref{geo:chain} holds,
the last identity by the homotopy at each vertex. By relativity,
\begin{equation}\label{geo:incidence}
 A_i(\sigma)(\tau)\ne0\ \Longrightarrow\
            F(x,y)=y\quad\text{for some }(x,y)\in\tau\times\sigma .
\end{equation}
The homotopy is used for the evaluation on the full cycle, so no
regularity of individual intersections is required.

\subsection{Counting triangles}

\begin{proof}[Proof of Theorem~\ref{geo:S}]
For a planar target compose with its inclusion into the sphere.
Suppose first that $X$ is pure. Use $d=2$, $\nu=|\cdot|_0$,
$F(x,y)=f(x)$ and Lemma~\ref{geo:obstruction}(b) with
Theorem~\ref{geo:R}. Every source simplex counted by
\eqref{geo:incidence} lies in a triangle whose image meets $\sigma$.
One triangle accounts for at most three faces of a given dimension.
Thus for every triangulation of the target some target simplex meets
at least $\eta N/3$ distinct triangle images. Each point has a
neighborhood disjoint from all the triangle images missing that point,
since the family is finite and its members closed. Taking mesh below a
Lebesgue number gives a point belonging to at least $\eta N/3$ images.

For the general case, $\Gamma$ admits no nontrivial free splitting.
Indeed $\Hom(\Gamma,\Z)=0$ by finite abelianization, and
$H^1(\Gamma,\ell^2\Gamma)=0$ by property~(T) or
Lemma~\ref{geo:banach}. In the latter case induction gives the regular
representation of $G$, with gap on each factor by nonamenability
(use the original almost direct product before pulling back across a
finite kernel). For a splitting $\Gamma=A*B$ with both factors
nontrivial the signed path from a vertex of the Bass--Serre tree to
its translate gives a cocycle in $\ell^2\Gamma$, since edges have one
orbit and trivial stabilizer. Its squared norm is the path length,
unbounded along powers of a cyclically reduced word of length two.

The components of the union of closed triangles are joined by the
remaining graph. Van Kampen gives the free product of their fundamental
groups and a free group. Thus one pure component carries the whole
fundamental group isomorphically (take any if $\Gamma=1$). Its preimage
is connected of degree $N$. Apply the pure case there and divide the
count by $N|X(2)|$.
\end{proof}

\subsection{Moving the test simplices}

Fix a smooth triangulation of $M$ and its lifts to $Y$. We give the
construction for $1\le d\le m$ and a fixed closed connected oriented
smooth target $D$ of dimension $d$. For Euclidean targets we use
the one-point compactification. Choose triangulations of $D$ of
vanishing mesh and uniformly bounded valency. For example, on the
ordered simplices of a fixed triangulation use cumulative barycentric
coordinates $0\le t_1\le\cdots\le t_j\le1$. Subdivide by the grid of
step $1/k$, splitting cubes by ordering the fractional parts of
$kt_i$. The faces given by equal neighboring coordinates or endpoints
carry the same subdivision as on adjacent simplices. Valencies are
bounded by the grid bound times a constant of the original triangulation.
On a parameter simplex we always measure distances in its unit affine
model, independently of the mesh.

Choose finitely many smooth vector fields spanning $TM$ everywhere,
using charts and cutoffs. Lift them to $Y$ and compose their flows in a
fixed order with times $t$ in a small cube $Q=[-a,a]^b$. Write $\psi_t$
for the resulting diffeomorphism, with $\psi_0=\id$. We use the
following estimates uniformly over the covers. The map
$(x,t)\mapsto\psi_t(x)$ is Lipschitz with uniformly bounded derivative
and displacement at most a small $\rho>0$. For $T$ uniform on $Q$,
$1/(d+1)\le\lambda\le1$, and $u+\lambda Q\subseteq Q$,
\begin{equation}\label{geo:flow}
  \Pr[\psi_{u+\lambda T}(x)\in B(z,r)]\le C r^m
              \qquad(x,z\in Y,\ 0<r\le 2r_0).
\end{equation}
A ball of radius $2\rho+4r_0$ meets only boundedly many lifted simplices.

Indeed at each point an $m$-tuple of parameter derivatives is invertible
at time zero. By compactness choose finitely many coordinate
neighborhoods and shrink $Q$ so that on each neighborhood the chosen
derivative matrix differs from a fixed invertible matrix by less than
half its least singular value. With the other parameters fixed,
integration on segments gives a uniform lower Lipschitz bound in those
$m$ variables in the chart. The preimage of a ball has coordinate
diameter $O(r)$ there, so conditioning on the other variables proves
\eqref{geo:flow}, with a factor at most $(d+1)^m$ for scaling. The charts
can be taken uniformly bi-Lipschitz on their working neighborhoods,
and the estimates lift to covers. Choose $\rho,r_0$ small enough that
each ball of the indicated radius lies in one lift of a vertex star,
using a Lebesgue number on $M$. The star meets only boundedly many
simplices in the lift.

Assign independent uniform parameters $T_v\in Q$ to the vertices of
$D$ and extend affinely on each simplex to $t(y)$. Use the map
\begin{equation}\label{geo:moving}
       F(x,y)=f(\psi_{t(y)}(x)),\qquad
       u_P(x,y)=\psi_{t(y)}(x)\quad\text{on }P=\tau\times\sigma,
\end{equation}
where $\dim\sigma=i$ and $\dim\tau=d-i$. Contracting $t$ to zero gives
the required homotopy at every source vertex. Each $u_P$ has uniformly
bounded Lipschitz constant on the product of unit models. At any fixed
point of $P$ some barycentric coefficient in $\sigma$ is at least
$1/(d+1)$. Condition on all other vertex parameters and use
\eqref{geo:flow} for that coefficient. This gives the same probability
bound $Cr^m$ for the evaluation of $u_P$.

\begin{proposition}\label{geo:content}
Suppose the lifted triangulations in a family of connected $N$-sheeted
covers satisfy either hypothesis of Lemma~\ref{geo:obstruction} for
$\nu=|\cdot|_0$ uniformly in degrees below $d$. Then for every continuous
$f\colon Y\to D$ some fiber satisfies
$\mathcal C^{m-d}_{r_0}(f^{-1}(y))\ge c\vol(Y)$.
\end{proposition}

\begin{proof}
Suppose every fiber has a cover by open balls of radii at most $r_0$
with total $(m-d)$-cost below $\beta N$, where $\beta>0$ will be fixed
independently of $f,Y$. Take finite subcovers by compactness. Each union
also covers the preimage of a neighborhood of the corresponding target
point since $f$ is closed. Take mesh so small that for each closed
simplex $\sigma$ one such union of balls $\mathcal B_\sigma$ covers
$f^{-1}(\sigma)$.

Let $Z_\sigma$ count the source $(d-i)$-simplices $\tau$ for which
$u_P(P)$ meets a ball of $\mathcal B_\sigma$. This dominates
$|A_i(\sigma)|_0$ by \eqref{geo:incidence}. For a fixed ball of radius
$r$ only boundedly many $\tau$ can contribute, by bounded displacement
and the simplex count. A deterministic net of $O(r^{-d})$ points on
$P$ detects a hit by testing the doubled ball, by the Lipschitz bound.
At each net point the probability is $O(r^m)$, so the contribution of
one ball to the expectation is $O(r^{m-d})$. In particular,
\[
     \mathbb E Z_\sigma\le C_*\beta N,\qquad
     \Pr[Z_\sigma\ge\eta N]\le C_*\beta/\eta .
\]
Each event depends only on the parameters at the vertices of $\sigma$.
The number of other simplices sharing any of those vertices is bounded
by a constant $L$ independent of the mesh. Choose $\beta$ with
$\mathrm e(L+1)C_*\beta/\eta<1$. The symmetric Lov\'asz local lemma
\cite[Theorem~1.1]{geomMT} gives a choice avoiding all events, in
contradiction with Lemma~\ref{geo:obstruction}. Take
$c=\beta/\vol(M)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geo:T}]
Use Theorem~\ref{geo:R} for integral cochains in degrees zero and one,
and apply Proposition~\ref{geo:content} with $d=2$. Hausdorff measure
dominates the content up to a dimensional factor, by covering sets of
sufficiently small diameter by balls.
\end{proof}
\section{A Lipschitz waist in codimension three}\label{geo:waist}

In degree two we have a local estimate for integral mass. To use it for
waists we must count intersections with multiplicity. We keep the
cochain maps of \eqref{geo:chain} and estimate individual coefficients
by fixing a different target value on each test cell. This separates
the chain identities from the regularity requirements for counting
points.

\begin{theorem}\label{geo:V}
Let $M$ be a closed connected Riemannian $m$-manifold, $m>3$, satisfying
the assumptions of Theorem~\ref{geo:U} on its fundamental group and
universal cover. For $D=\R^3$ or a fixed closed connected oriented
Riemannian three-manifold there exists $c>0$ such that every Lipschitz
map $f\colon Y\to D$ on a connected finite Riemannian cover of $M$
has a fiber satisfying
\begin{equation}\label{geo:waist3}
                    \mathcal H^{m-3}(f^{-1}(y))\ge c\vol(Y).
\end{equation}
If $\mathcal H^{m-2}(f^{-1}(y))=0$ for every $y$, the bound holds on a
set of positive target measure. In this case a smooth map admits a
regular value satisfying \eqref{geo:waist3}.
\end{theorem}

This applies, for example, to all finite covers of a fixed closed
locally symmetric manifold associated to a torsion-free irreducible
lattice of total real rank at least three. Examples include compact
quotients of $\mathrm{SL}_4(\R)/\mathrm{SO}(4)$ and irreducible compact
quotients of three hyperbolic planes.

For comparison, \cite[Definition~95 and Conjectures~96, 99]{Survey}
ask for regular values of smooth maps. A constant map illustrates the
need for a restriction in such a statement. Conjecture~96 varies the
lattice in a fixed simple group. Here the base is fixed, and the
connectivity condition relevant for the covering argument is on the
universal cover. Fr{\k a}czyk--Lowe \cite[Theorems~1.5 and~1.9]{geomFL}
use minimal submanifolds to treat all compact quotients of split simple
groups in a range linear in rank, including $d\le\lfloor n/8\rfloor$
for $\mathrm{SL}_n$, with generalized piecewise linear maps. Their
stationary varifold results also include the octonionic hyperbolic
plane in codimensions one and two. They announce further applications
to actions, infinite-volume homology and nonabelian expansion
\cite[p.~4]{geomFL}, extending the program of \cite{geomFLold}.

\subsection{Counting points in moving cells}

We retain the notation and construction of \eqref{geo:moving}, for
$1\le d<m$. Fix a target $i$-simplex $\sigma$ and let $\tau$ run over
the source $(d-i)$-simplices, with $P=\tau\times\sigma$. Two estimates
will be needed, with constants independent of $Y$, the mesh and $f$.

First, if $E$ is an open set covered by balls of radii at most $r_0$
with $\sum_j r_j^{m-d+1}<\delta$, then
\begin{equation}\label{geo:boundary}
 \Pr[\text{some }\tau\text{ has }u_P(\partial P)\cap E\ne\varnothing]
                           \le C_1\delta .
\end{equation}
For each ball and each of the boundedly many candidate source simplices
use a net on $\partial P$ of size $O(r_j^{-(d-1)})$ such that a hit
gives a hit of the doubled ball at a net point. Sum the probabilities
from \eqref{geo:flow}.

Second, for compact $Z\subset Y$ of finite $\mathcal H^{m-d}$ measure,
\begin{equation}\label{geo:counts}
            \mathbb E\sum_\tau\#u_P^{-1}(Z)
                            \le C_2\mathcal H^{m-d}(Z).
\end{equation}
The count is in the parameter domain, including distinct points
with the same image. For $s>0$ first count the largest cardinality
of a subset of $u_P^{-1}(Z)$ with pairwise distances at least $s$.
This is measurable since the existence of $k$ such points is a closed
condition on the parameters by compactness. For arbitrary $\delta>0$
cover $Z$ by open balls with radii much smaller than $\min(s,r_0)$ and
\[
                    \sum_j r_j^{m-d}\le C\mathcal H^{m-d}(Z)+\delta .
\]
For each ball cover $P$ by $O(r_j^{-d})$ fixed pieces of diameter
less than $s$ with images of diameter at most $r_j$, using the uniform
Lipschitz bound on $u_P$. Each piece contributes at most one separated
point, and a hit requires a specified evaluation in the doubled ball.
Again there are boundedly many candidate $\tau$ for the ball.
Summing the expected upper bounds, taking $\delta\downarrow0$ and
then $s\downarrow0$ proves \eqref{geo:counts} by monotone convergence.

\subsection{Estimating a relative degree at a fixed target value}

\begin{proposition}\label{geo:masswaist}
Suppose the lifted triangulations in a family of connected $N$-sheeted
covers satisfy Lemma~\ref{geo:obstruction}(b) with $\nu=\|\cdot\|_1$
uniformly for target dimension $d<m$. Then the conclusion of
Theorem~\ref{geo:V} holds in codimension $d$, with exponents $m-d$
and $m-d+1$.
\end{proposition}

\begin{proof}
Take a closed target, using inverse stereographic projection for
$\R^d$, which preserves null sets in both directions on its image.
We may assume that
\begin{equation}\label{geo:fiberhyp}
 \begin{aligned}
  \mathcal H^{m-d+1}(f^{-1}(z))&=0 &&\text{for every }z,\\
  \mathcal H^{m-d}(f^{-1}(z))&<\beta N &&\text{for almost every }z
 \end{aligned}
\end{equation}
and seek a contradiction for a uniform $\beta>0$. If the first line
fails, the offending fiber has infinite $\mathcal H^{m-d}$ measure.
The fiber measures are measurable. For example at each positive scale
take the infimum of costs over finite open covers of the compact fiber
by sets of diameter strictly below that scale. Strict sublevel sets
are open since $f$ is closed, and letting the scale decrease to zero
computes Hausdorff measure up to the normalizing factor.

Fix $\delta>0$. By the first line of \eqref{geo:fiberhyp} each fiber
has a finite cover by open balls of radii at most $r_0$ of total
$(m-d+1)$-cost below $\delta$. This covers $f^{-1}(O)$ for some open
coordinate ball $O$ about the target point. Refine the target with the
bounded valencies of Section~\ref{geo:overlap} so that each closed
simplex $\sigma$ lies in a chosen such ball $O_\sigma$.

For each $\sigma$ choose $z_\sigma\in O_\sigma$ satisfying the second
bound in \eqref{geo:fiberhyp} and the following additional condition.
For almost every choice of the random parameters, on every
$P=\tau\times\sigma$ the preimages of $z_\sigma$ under $f\circ u_P$
are finite in number, interior, and differentiability points with
invertible derivative in affine coordinates.

To justify this order of choices, first fix the parameters. The map
$f\circ u_P$ is Lipschitz on a compact $d$-polytope. Its boundary
image is null, as is the image of its nondifferentiability set by
Rademacher's theorem and the Lipschitz bound. The image of the
singular differentiability points is null by the area formula in
equal dimensions. At every remaining preimage the first-order
approximation is invertible, making the preimage isolated. Compactness
then gives finiteness. These exceptional sets are jointly measurable
for the completed product measure. Indeed the differentiability
conditions in a chart are Borel in the parameters and the interior
point, using limits of difference quotients on the coordinate axes
and a countable dense set of increments for the differentiability
test. The exceptional parameter-value pairs are projections of Borel
sets in Polish spaces, hence universally measurable. Fubini and the
finiteness of the complex give the stated choice.

Use \eqref{geo:moving} in the diagonal construction to define $A_i$.
Declare a target simplex $\sigma$ bad in either of the following cases.
\begin{itemize}
\item for some $\tau$, the set $u_P(\partial P)$ meets $f^{-1}(O_\sigma)$,
\item $\sum_\tau\#(f\circ u_P)^{-1}(z_\sigma)\ge\eta N$.
\end{itemize}
By \eqref{geo:boundary}, \eqref{geo:counts} and Markov's inequality,
the probability is at most $C_1\delta+C_2\beta/\eta$. Each event
depends only on the parameters at vertices of $\sigma$. Take
$\delta,\beta$ small enough that the local lemma with the same bounded
dependency degree as before gives positive probability of avoiding all
bad simplices. We can also impose the finitely many conull conditions
on preimages.

For a good simplex $\sigma$ consider the evaluation on the relative
fundamental chain of $(P,\partial P)$. In the map
\[
                   (x,y)\longmapsto \big(f(u_P(x,y)),y\big)
\]
contract only the second coordinate to $z_\sigma$ inside $O_\sigma$.
Throughout this homotopy the image of $\partial P$ avoids the diagonal.
Indeed on $\partial P$ the first coordinate lies outside $O_\sigma$
and the second remains in it. We thus have a homotopy of maps of
pairs from $(P,\partial P)$ to
$(D\times D,(D\times D)\setminus\Delta)$. It preserves the evaluation of the
relative Thom class on $[P,\partial P]$. At the endpoint the
restriction to $D\times\{z_\sigma\}$ is a local orientation class
up to sign. Excision in disjoint small balls about the finitely many
preimages therefore gives
\[
 |A_i(\sigma)(\tau)|=
 \left|\sum_{p\in (f\circ u_P)^{-1}(z_\sigma)}
               \deg_p(f\circ u_P)\right|.
\]
In oriented charts about such a $p$, the increment is $Av+o(|v|)$
with $A$ invertible. On a sufficiently small sphere the error is less
than half the least singular value of $A$ times $|v|$. Straight-line
homotopy to $A$ avoids zero there, giving local degree
$\operatorname{sgn}\det A$. Hence
\[
          \|A_i(\sigma)\|_1\le
                    \sum_\tau\#(f\circ u_P)^{-1}(z_\sigma)<\eta N .
\]
The maps $A_i$ themselves still come from the original common map,
so \eqref{geo:chain} holds even though the values $z_\sigma$ used
for the estimates vary from cell to cell. This contradicts
Lemma~\ref{geo:obstruction}. Taking $c=\beta/\vol(M)$ yields the
positive-measure conclusion, and Sard's theorem gives a regular value
for smooth maps under the stated fiber hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geo:V}]
The global integral mass bounds in degrees zero and one from
Theorem~\ref{geo:R} and the local bound in degree two from
Theorem~\ref{geo:U} give Lemma~\ref{geo:obstruction}(b) for $d=3$.
Apply Proposition~\ref{geo:masswaist}.
\end{proof}

\subsection{Other source complexes}

\begin{corollary}\label{geo:aux}
In Theorem~\ref{geo:V} the conditions on the fundamental group and
universal cover of $M$ may be replaced by the existence of a Lipschitz
map $i\colon X\to M$ from a finite complex satisfying
Theorem~\ref{geo:U} with $[\pi_1(M):i_*\pi_1(X)]=l<\infty$.
\end{corollary}

\begin{proof}
The pullback of $Y$ to $X$ has at most $l$ components, by counting the
orbits of $i_*\pi_1(X)$ in a transitive sheet set. Choose one component
$X'$ of degree $N'\ge N/l$, with lift $i'\colon X'\to Y$. Use the
cochain obstruction on $X'$ and
$u_P(x,y)=\psi_{t(y)}(i'(x))$ in the proof of
Proposition~\ref{geo:masswaist}. The evaluation bound uses only the
flows on $Y$, and the Lipschitz constants on the unit source simplices
are uniform. For the simplex count divide each base simplex into finitely
many pieces mapped into small balls whose fixed enlargements are evenly
covered. For each piece the different lifts map to distinct sheets of
the enlarged ball by the pullback construction. Choosing the pieces,
$\rho$ and $r_0$ sufficiently small relative to the injectivity radius,
a single ball of radius $\rho+2r_0$ in $Y$ can approach the image of at
most one such lift per piece. Thus the same counting estimates hold
with $N'$ in place of $N$, proving the conclusion.
\end{proof}

In particular let $M=M_0\# B$ for $M_0$ as in Theorem~\ref{geo:V} and
$B$ simply connected and closed. Use the three-skeleton of $M_0$,
choosing the gluing ball disjoint from it. The inclusion into $M$
induces an isomorphism on fundamental groups. Cells of dimension at
least four do not affect the second homology of the universal cover of
the skeleton on passing to $M_0$. The conclusion therefore persists
even when the summand adds free second homology on each sheet.

\begin{corollary}\label{geo:affine}
Let $X$ be a pure three-dimensional complex as in Theorem~\ref{geo:U}.
For every map of a connected finite cover $Y$ into $\R^3$ affine on
the lifted simplices, some point belongs to the images of at least
$c_X|Y(3)|$ distinct tetrahedra.
\end{corollary}

\begin{proof}
Perturb the vertex images into general position. Take a triangulation
of the sphere with arbitrarily fine affine simplices around the compact
image, in general position with respect to the finitely many image
simplices. One can use a fine triangulated box containing the image
in its interior, translate and rotate it generically, and cone its
boundary outside. For $F(x,y)=f(x)$ in the diagonal construction a
complementary pair has at most one intersection, transverse and
interior when present. The absolute evaluation is therefore at most
one. Apply Lemma~\ref{geo:obstruction}(b) with integral mass as in
Theorem~\ref{geo:V}. A tetrahedron has at most six faces of any fixed
dimension, so some target simplex meets at least $\eta N/6$ distinct
tetrahedron images. Let the mesh and then the perturbation go to zero,
passing to subsequences with the same tetrahedra and a common limiting
point by finiteness and compactness.
\end{proof}
\section{Integral systoles in codimension two}\label{geo:systolic}

For a finite integral Lipschitz chain $z=\sum_i n_i\sigma_i$, written
with distinct singular simplices, put
\[
            \operatorname{mass}(z)=
                  \sum_i |n_i|\int_{\Delta^k} J_k\sigma_i .
\]
Write $\operatorname{sys}_k(Y;\Z)$ for the infimum of this mass among
cycles representing nonzero integral homology classes, including torsion,
with value $+\infty$ if the group vanishes.

\begin{theorem}\label{geo:systoles}
Let $M$ be a closed connected oriented Riemannian $m$-manifold, $m>3$,
with $H_2(\widetilde M;\R)=0$ and fundamental group as in
Theorem~\ref{geo:U}. There are $\eps,C>0$ depending only on $M$ such
that on every connected finite Riemannian cover $Y$ every integral
Lipschitz $(m-2)$-cycle $z$ satisfies
\[
 \operatorname{mass}(z)\le\eps\vol(Y)\quad\Longrightarrow\quad
 z=\partial b,\qquad \operatorname{mass}(b)\le C\operatorname{mass}(z)
\]
for an integral Lipschitz chain $b$. In particular,
$\operatorname{sys}_{m-2}(Y;\Z)\ge\eps\vol(Y)$.
Under hypothesis~\ref{geo:real} with $r\ge3$ on a connected infinite
cover, every such cycle has a compactly supported filling with the
same linear bound and no mass restriction.
\end{theorem}

Bader--Sauer \cite[\S3]{geomBSW} prove uniform linear isoperimetry for
boundaries in dimensions $m-2$ and $m-1$ on finite covers in the
property~(T) case. For split simple groups in the range of
Fr{\k a}czyk--Lowe \cite[Theorem~1.9(1)]{geomFL}, including
$\mathrm{SL}_n(\R)$ for $n\ge16$ in codimension two, the lower
bound for the systole already follows by their argument in the
proof of Theorem~1.10. Minimize mass in a nonzero integral class
to obtain a nonempty stationary integral varifold and apply their
volume estimate. Combined with \cite[\S3]{geomBSW}, this gives
the small-cycle filling assertion on finite covers of a fixed
oriented base in that range. The argument below also covers lower
ranks and products under the hypotheses of Theorem~\ref{geo:U},
and gives unrestricted fillings on the indicated infinite covers.

\begin{proof}
Fix a smooth triangulation $T$ of $M$ and let $D$ be the dual cell
decomposition. Use the same notation on every cover. Orienting dual
cells compatibly, cellular chains on $T$ correspond to complementary
degree cochains on $D$, with the boundary corresponding up to sign to
the coboundary. This preserves counting $\ell^1$ norm and identifies
finite support on the two sides.

Let $S$ be a fixed subdivision triangulating $D$. There are integral
cochain maps and a cochain homotopy
\[
 P\colon C^*(D)\to C^*(S),\qquad Q\colon C^*(S)\to C^*(D),\qquad
                         1-QP=dK+Kd.
\]
Indeed use the subdivision chain map, a cellular approximation to the
identity in the reverse direction, and a cellular homotopy of the
composite to the identity. Choose the lifts using homotopies to the
identity on the base. On the universal cover these are finite matrices
over the group ring, so on every cover the maps preserve finite support
and have uniformly bounded $\ell^1$ norms.

For an integral two-cocycle $a$ on $D$ with $\|a\|_1$ sufficiently small
compared with the finite degree $N$, Theorem~\ref{geo:U} on $S$ makes
$Pa$ exact. Apply the integral degree-one bound of Theorem~\ref{geo:R}
to any primitive and subtract a gradient to write
$Pa=du$ with $\|u\|_1\le C\|Pa\|_1$. On infinite covers use
Proposition~\ref{geo:compact} directly for $Pa$, with finite support
and no smallness assumption. In both cases
\[
                   a=d(Qu+Ka),\qquad \|Qu+Ka\|_1\le C'\|a\|_1 .
\]

Set $k=m-2$. The deformation estimate we need for Lipschitz cycles is
\begin{equation}\label{geo:deform}
 z=c+\partial h,\qquad
 \|c\|_1+\operatorname{mass}(h)\le C_0\operatorname{mass}(z)
\end{equation}
with $c$ a simplicial $k$-cycle and $h$ a finite Lipschitz chain.
For finite covers this is \cite[Theorem~3.1]{geomBSW}, since simplex
shapes are uniformly bounded and volumes bounded away from zero.
For clarity the local deformation argument works also on infinite
covers. A finite chain meets only a finite subcomplex. In descending
dimensions $l>k$ project in each $l$-simplex from a center $a$ in a
fixed interior ball radially to its boundary. Almost every center
misses the compact image, which has zero $l$-volume. In the affine
model the projection has local Lipschitz constant at most
$C|x-a|^{-1}$ and the straight homotopy has bounded speed in time.
Consequently the $k$-Jacobian of the projected map and the
$(k+1)$-Jacobian on the homotopy prism are bounded by
$C|x-a|^{-k}$ times the original $k$-Jacobian. The factor is uniformly
integrable in the center since $l>k$. Averaging controls the sum of
projected and homotopy masses, so choose such centers at each stage.
The projections agree on common faces, and on the compact image
avoiding the chosen centers the maps are Lipschitz. The prism formula
on cycles gives the required homology at each step.

The final cycle lies in a finite $k$-complex. Its coefficients in
cellular homology are the relative degrees on the open $k$-simplices,
bounded in absolute value by the mass over each simplex divided by
its volume. Indeed at almost every interior value the degree is the
signed count of regular preimages off the singular simplex boundaries,
and the area formula integrates the absolute counts. Subtracting the
corresponding simplicial cycle leaves a Lipschitz boundary inside the
$k$-skeleton, by the simplicial and Lipschitz homology comparison on a
finite polyhedron. Such a filling has $(k+1)$-mass zero. This proves
\eqref{geo:deform} with uniform constants.

In the finite case choose $\eps$ so small that
$\|P\| C_0\eps\vol(M)$ is below the threshold of Theorem~\ref{geo:U}
on $S$. Apply the preceding dual cochain argument to $c$ in
\eqref{geo:deform}, dualize the primitive back to a simplicial filling
and add $h$. The lifted simplices have uniformly bounded volumes, which
gives the desired mass estimate.
\end{proof}

\begin{corollary}\label{geo:freedom}
Suppose in addition that $M$ is nonpositively curved and
$H^2(M;\R)\ne0$. On all connected finite covers,
\[
 \eps\vol(Y)\le\operatorname{sys}_{m-2}(Y;\Z)\le C_M\vol(Y),\qquad
 \frac{\operatorname{sys}_2(Y;\Z)\operatorname{sys}_{m-2}(Y;\Z)}
      {\vol(Y)}\ge c_M\operatorname{inj}(Y)^2 .
\]
\end{corollary}

\begin{proof}
Both homology groups have positive rank by universal coefficients,
Poincar\'e duality and transfer. Transfer of a fixed integral
$(m-2)$-cycle of infinite order has mass at most $N$ times its original
mass and pushes forward to $N$ times its class. This gives the upper
bound.

For the remaining lower bound take a mass-minimizing integral current
in a nonzero integral two-class. We use the standard compactness and
deformation theorems for integral currents on compact manifolds, as in
\cite[proof of Theorem~1.10]{geomFL}. Integral current homology agrees
with integral singular homology, and the current associated to a
Lipschitz cycle has at most its Lipschitz mass. The minimizing current
gives a stationary varifold, since flows preserve its homology class.
Write $\mu$ for its mass measure and choose a point of positive integer
density. In a ball about this point of radius $s<\operatorname{inj}(Y)$
the radial function $\rho$ satisfies
$\operatorname{Hess}(\rho^2/2)\ge g$ by Hessian comparison on the
Hadamard cover. For a nonnegative decreasing smooth radial cutoff
$\chi$ supported in this ball, the tangential divergence of
$\chi(\rho)\rho\nabla\rho$ is at least $2\chi(\rho)+\rho\chi'(\rho)$,
since the tangential gradient of $\rho$ has norm at most one.
Stationarity thus gives
$2\int\chi(\rho)\,d\mu\le-\int\rho\chi'(\rho)\,d\mu$.
Approximating radial indicators gives
$2\mu(B_s)\le s\,\frac{d}{ds}\mu(B_s)$ distributionally. Hence
$\mu(B_s)/s^2$ is nondecreasing and at least $\pi$ by the density at
the center. Letting $s$ increase to the injectivity radius proves the
claim with Theorem~\ref{geo:systoles}.
\end{proof}

For instance, let $M$ be a closed irreducible quotient of
$(\Hh^2)^3$ by a torsion-free lattice in $\mathrm{PSL}_2(\R)^3$.
The product K\"ahler form descends and its top power has positive
integral. The four-systole is therefore comparable to volume, and the
integral $(2,4)$ systolic ratio tends to infinity on every tower with
injectivity radius tending to infinity. Such towers exist by residual
finiteness of the finitely generated linear group. Indeed cocompactness
gives only finitely many conjugacy classes represented by closed
geodesics of bounded length, and one can exclude successive finite
sets of representatives in nested finite-index normal subgroups.
For regular congruence covers of degree $N$ in the setting of
Belolipetsky--Weinberger \cite[Theorem~4.1 and \S5]{geomBW}, their
two-systole lower bound gives a lower bound $c_M(\log N)^2$ for this
ratio. Fr{\k a}czyk--Lowe \cite[Theorem~1.10]{geomFL} obtain power-law
systolic freedom on principal congruence covers of compact octonionic
hyperbolic manifolds.
\clearpage
\markboth{References}{References}
\phantomsection\addcontentsline{toc}{section}{References}
\raggedright
\end{document}